\documentclass[11pt]{amsart}
\usepackage[a4paper,textwidth=6.5in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ph}{\varphi}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\leanrepo}{\href{https://github.com/paf0186/math/tree/74128b7f88637bd38187165238ca05a0ab887439/submitted-lean/young-eight}{\nolinkurl{github.com/paf0186/math}, commit \texttt{74128b7}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\newcommand{\Z}{\mathbb Z}
\title[Young's theorem on Hadamard orders in Lean]{A Lean proof of Young's theorem that almost all\\
multiples of eight are Hadamard orders}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}
\begin{document}
\begin{abstract}
We give a formal proof of Caden Young's theorem on the number of
multiples of eight that are not real Hadamard orders. The proof in
Lean follows Young's matrix construction. It counts the exceptions
by bounding the number of unsuccessful cofactors for each prime
divisor in a chosen range. This step uses the formal proof of the generalized Riemann
hypothesis for Dirichlet $L$-functions. Young's own count does not
require that theorem.
\end{abstract}
\maketitle

\section{Introduction}

Write $H(v)$ if there is a real sign matrix $A$ of order $v$ with
$AA\tr=vI$. Put
\[
 E_b(X)=\#\{1\le m\le X:H(bm)\text{ fails}\},\qquad
 D(x)=\#\{1\le v\le x:H(v)\}.
\]
The following is the form of Young's result checked in Lean.
In the eventual inequalities $X$ and $x$ are natural numbers.

\begin{theorem}[Young {\cite[Theorem 1.1]{Y}}]\label{main}
For each real $\eta>0$, for all sufficiently large $X$,
\[
 E_8(X)\le X(\log\log X)^{-1+\eta}.
\]
In particular $E_8(X)=o(X)$ and $\liminf_{x\to\infty}D(x)/x\ge1/8$.
Also $E_{64}(X)=o(X)$.
\end{theorem}

We have written the estimate $E_8(X)\ll X(\log\log X)^{-1+o(1)}$
of \cite[Theorem 1.1]{Y} with a separate threshold for each $\eta$.

Young \cite[Theorem 1.1]{Y0} proved $H(64m)$ for a positive lower
proportion of odd $m$. Farrell \cite[Theorem 3.1]{F} and
\cite[Theorem 1]{F16} proved the almost all assertions with
multipliers 64 and 16 respectively. The last assertion of
Theorem~\ref{main} is included to record the resulting proof of the
earlier conclusion for 64. We claim no new theorem.

The contribution of this note is the formal verification and an
account of the changes of proof. Young \cite[Sections 9 to 11]{Y}
averages over pairs of prime divisors. We bound the number of failures
for one divisor at a time. This replaces Lemma 9.2, both lemmas of
Section 10 and the corresponding second moment in Section 11.
We did not formalize those arguments. We use Alp\"oge's theorem
on zeros \cite{Alpoge}, proved in the imported library \cite{GRH}. The Lean
statement of Theorem~\ref{main} has no hypothesis about primes or
zeros.

\section{The finite construction}\label{matrices}

We give the reduction to the matrix result of
\cite[Theorem 2.1]{Y} and describe how that result was verified.
Write $R(t,b)$ for a weighing matrix of weight $t$ and order $tb$
whose columns have $t$ labels, each occurring on exactly one nonzero
entry in every row. The column Gram identity gives $b$ columns of
each label. Lean indexes these columns by the label and a member of
a set of size $b$. Direct sums add widths at fixed weight. Multiplying
each class of columns on the right by a Hadamard matrix of order $b$
gives $H(tb)$, since this replaces one sign per class by $b$ signs
and multiplies the Gram matrix by $b$ \cite[Lemma 2.1]{Y0}.

\subsection*{Parameters and the second width}
A packet of length $l$ and order $B$ is a polynomial
$P(z)=\sum_{i=0}^{l-1}P_i z^i$ with $P(z^{-1})\tr P(z)=2l I_B$.
Split the indices into two equal colour classes. In each $P_i$
each row has one sign per column colour and each column has one
sign per row colour, with zeros elsewhere. By \cite[Lemma A.1]{Y0}
and direct sums, for large $X$ we can take one $B=2^{k+1}$, $k\ge2$,
through length $4X$ as in \cite[Section 2.1]{Y}. Put
\[
 g=16^{6B},\qquad G=64g,\qquad D=2gG,\qquad M=Dg=2^{7+72B}.
\]
Here $D$ without an argument is a parameter.
Lean obtains $k+1\le4644945\cdot11^{\log^*(8X)}$ by constructing
packets through $8X$ and restricting the lengths. Here $\log^*$
counts binary logarithms down to at most two. The larger cutoff
allows reuse of a logarithm estimate. In particular,
$M=(\log\log X)^{o(1)}$. As in \cite[Section 2.1]{Y}, apply
$11^{\log^* y}=o(y)$ after four binary logarithms to bound $\log B$.
For the little-oh assertion, $11\log_2 y\le y/2$ above a fixed
threshold, so the ratio decreases geometrically with the number of
iterations. Substituting the $n$-cycle in a packet of length $n$ gives
$R(2n,B/2)$. Label each column by its position and colour.
The cycle visits every coefficient once in each block row.

Let $L=De$ with $e$ positive and odd. Write $n+u=QL\le4X$,
$Q>0$, $g\mid Q$, $u$ odd and $v=L-u$. Suppose
\[
 p=n-u-1\text{ is prime},\qquad
 \min(u,v)\ge8gG^2,\qquad L\ge100(u+1),\qquad L\ge u\log^3 u.
\]
For all sufficiently large $u$, Young's Theorem 2.1 gives
$R(2n,4d')$ with $d'$ odd and $d'\ll B^2L^{14}$.
The threshold and the constant in Lean are independent of $X,k$
and all the arithmetic data. In particular the width implication
works at any cutoff with the requisite packets.

\subsection*{How the row counts are verified}
Young \cite[Sections 2 to 7]{Y} starts with weight $n$ and $2n$
labels. The defect of a set $S$ of labels is the number of rows
seeing $S$ less the number seeing its complement. At zero defect,
choose the member of each complementary pair containing one fixed
label. Equal finite cardinalities give bijections of the two row
fibres. The sum and difference of paired rows see every label once
and have weight $2n$. The Lean objects used for correcting the defect
contain the matrices and their incidences, so subtraction of a formal
count always requires a realization of its negative.

We made the following choices for the initial matrices.

\begin{itemize}
\item For \cite[Lemma 3.1]{Y} the matrices of
Verma \cite[Lemmas 3.1 and 3.2]{V} are tensored with cyclic
masks. Interchanging the two tensor indices is a simultaneous
permutation. For an interval of length $2a$, take one column of a
length $a$ packet. Place its rows of one colour on the first $a$
positions and the others on the next $a$. Each position carries
one sign. Translating a row does not change its autocorrelation,
so their Gram sum is $2aI$ by the diagonal column identity.
An extra singleton handles odd length. This verifies the scalar
Gram sum separately on each of the three intervals, as needed when
only some masks are used. For part (ii) the proof needs only
$u\ge2gG^2$ and $u+v=L$ with the packet and parity data.
\item In \cite[Lemma 4.1]{Y}, for a prime power $a$ exactly
dividing $r$, the odd prime construction has order $a^2+a+1$,
and the binary construction has order $2a^2-1$. Both are at most
$\sum_{d\mid a^2}d$. Tensoring gives an odd order at most
$r^2\sum_{d\mid r^2}1/d\le r^2(1+2\log r)$, enough in place of
the Euler product estimate. A zero square uses the one by one zero
matrix.
\item In \cite[Sections 4.1 to 4.5]{Y} the exceptional labels on
the two sides are intervals of length $L$ overlapping in $2u$
places. An ordinary row uses the exceptional interval of its own
side, including the overlap. The shift of a sparse channel must be
injective on each support, also for the transposes. Summing the grid
coordinates modulo the largest factor order does this because only
one coordinate varies on each tagged support. Applying the same
permutation to rows and columns aligns the missing dense label
with the row index.
\end{itemize}

For \cite[Lemma 5.1]{Y}, a rectangle is a second difference of
set indicators under two disjoint exchanges. A third difference
changes the background of a rectangle by one exchange.
The formal lemma applies to any additive cost bound closed under
increasing the allowance. Suppose $a\ge3$ and the ground set
has size at least $a+3$. On $a$-sets the costs for an integral
vector $f$ of zero point degrees are $3a^2\|f\|_1$ rectangles, or,
when the pair degrees are even, $34a^3\|f\|_1$ doubled rectangles
and third differences. Taking cost to count signed generators
recovers the paper's assertion. In the latter proof the formal
argument adds a quadratic function of the incidence vector.
Its coefficients after summation are the pair degrees. Moving
backgrounds costs at most $11a$ third differences per rectangle,
and the even coefficients cost at most $a^2\|f\|_1$ doubled
rectangles. This gives $3\cdot11+1=34$.

For the ordinary groups in \cite[Section 6]{Y}, put
$a=u+1$, $\ell=L/2$ and $j=\ell-u$. The shifted packet uses
transposed taps. The product $\ell j$ replaces the least common
multiple, and widening makes both channel types identical. There
are $4b$ channels with $b=2B\ell j\le2BL^2$. The first, last and
middle leaves and the centre receive new labels $4a,8a,12a,16a$.
Subtracting their old offsets gives distinct nonzero exchange
positions, since the offsets are below $a$ and $L\ge100a$.
A global transposition changes the sign of the difference on the
surviving rows. Rows missing an exchange cancel. This gives actual
copies for both signs, at costs $3,13,16,13$ for the joint edge,
the change of marker, the doubled rectangle and the third difference.
Padding by unchanged groups permits the maximum cost over the
groups. Summing those costs would introduce a factor depending on $Q$.

For \cite[Section 7.2]{Y} write $n=2h_0+1$. The cyclic proof uses
both negative colours at position $h_0$ in place of colour zero at
$h_0$ and $h_0-1$. Together with the positive column at zero the
new positions are $h_0+1,2h_0,2h_0$, with colours preserved.
The exclusion in \cite[Section 7.2]{Y} permits the change in one
copy. The other three copies can stay balanced. Just two rows see
the first two chosen columns and only the chosen positive row sees
all three. Thus the two backgrounds differ by one exchange.

We detail the constants for \cite[Sections 4.5, 6.5 and 7.1]{Y}.
The product $d$ of the four square factor orders is odd and at
most $L^4$, since each order is at most
$(u+1)(1+\log(u+1))\le L$ eventually.
In one ordinary group the two defect arrays count $a$-sets of
missing labels with a marker on the opposite side. Their combined
norm is at most $N_0=8dL$. The matrix of point degrees by
marker on one side is the transpose of that on the other. Its
row and column sums vanish. Fix a root on each side. Each entry
outside the root row and column therefore gives
one rectangle on its row, its column and the two roots, with that
entry as coefficient. At most $aN_0$ signed joint exchanges clear
these matrices, at cost $3aN_0$. The norm left on each side is at
most $(1+4a)N_0\le5aN_0$. Moving rectangles to one marker preserves
the sum over markers, of norm at most $N_0$, with zero point
degrees and even pair degrees. Thus the two steps on each side
cost at most $16\cdot34(5+1)a^3 N_0$ copies.

Orient the exceptional rows at a fixed ordinary label, complementing
with a minus sign when the label is absent. Every label occurs in half
the rows and each pair in evenly many, by column orthogonality.
Thus point degrees vanish, and pair degrees are even by expansion
modulo two, since the row count is divisible by four. The common
ordinary side can be dropped, leaving $v$-sets. Their norm is at most
$8dL$ plus $16bL$ per ordinary copy. Hence we can take
\[
 K=8(3+192\cdot34)=52248,\qquad s=KdL^4,\qquad
 t\le16\cdot34\,v^3(8dL+16bsL).
\]
Here $s$ counts ordinary copies and $t$ counts cyclic units.
Consequently $s\le CdL^4$ and $t\le CdBL^{10}$ for
$C=K+16\cdot34(8+32K)=909589784$.
The row correction alone starts at $u=10$. The separate spacing
condition for the four squares can increase this threshold.
The row counts $8nd,16nbs,8nBt$ give
\[
 d'=d+2bs+Bt\le(1+5C)B^2L^{14}.
\]
The evenness of $B$ gives the required parity. The choices above
are interpretations and changes of construction. We found no
misprint or gap requiring a correction to Young's theorem.

\section{The prime test}

Take odd $m=rn$ in $[X,2X]$, where $r$ is prime,
$r\equiv1\bmod M$ and $r\le X$. Let $h$ be a positive integer,
$z=h\lfloor n/h\rfloor$, and seek primes $p,e$ with
\begin{equation}\label{test}
 z-4h\le p<z-3h,\qquad Y<e\le2Y,\qquad Me\mid 2n-1-p.
\end{equation}
This is \cite[(8.1)]{Y}. For $n\ge5h+3$, $p>2$ and
$u=n-1-p$ is odd with $3h\le u\le5h-2$. Since $Me=gL$,
$n+u=QL$ with $g\mid Q$. Suppose the size conditions of
Section~\ref{matrices} hold, $e>2$ and
$(1+5C)B^2L^{14}B/2\le r$. The two widths $B/2,4d'$ generate
$4r$. Choose $0\le i<B/8$ with $d'i\equiv r\bmod B/8$.
Then $4r-4d'i$ is a nonnegative multiple of $B/2$. Lean uses
\code{Young.R.fit}, since the gcd divides four and the product
is at most $4r$.

As $B\mid M$, the dyadic width at $(r-1)/B$ filled with a Sylvester
matrix of order $B/2$ gives $H(r-1)$. This avoids a second use of
the skew construction in \cite[Section 2.2]{Y}. Now
\cite[Lemma 3.3]{Y0} gives $H(4r)$. Filling the width $4r$ proves
$H(8m)$.

The theorem \code{Young.Eight.sectionEight} checks this implication
with the original sizes in \cite[Section 8]{Y}. It takes natural
$X$ and permits all integer $R$ in the stated range, including all
powers of two. The same bounded $k$ works for every test at $X$.
Indeed, take
\[
 \exp((\log X)^{9/10})\le R,\quad (2R)^{10}\le X,\quad
 R<r\le2R,\quad Y^{100}=R,\quad h=\lfloor Y/(\log X)^4\rfloor ,
\]
with $Y>0$. Then
$Y\ge(\log X)^6$ eventually, so $h\ge256\log X$ and $3h$ exceeds
both the fixed threshold and $8gG^2=256M$. Also $10h\le r\le n$
and $n+5h\le4X$. The inequality $e>Y\ge h(\log X)^4$ gives both
lower bounds on $L$ and makes $L-u$ large enough. Each of
$1+5C,B,D,B/2$ is at most $Y$. Thus the entire width cost is at
most $Y^{46}\le R$, which suffices without the intermediate
estimate $d'\ll R^{1/3}$. This separate test does not assert the
existence of those primes. We count using other sizes below.

\section{The short interval estimate}\label{si}

We give the analytic argument to specify the use of the theorem
on zeros. For $q$ a power of two with $q\le N$, a reduced class
$a\bmod q$, and a positive integer $h$ with $100h^2\le N$, let
$\theta(t,h;q,a)$ sum $\log p$ over primes in $(t,t+h]$ in that
class. We prove the following discrete estimate, uniformly for all
sufficiently large integers $N$,
\begin{equation}\label{slide}
 \sum_{t=\lfloor N/4\rfloor}^{4N}
 \left|\theta(t,h;q,a)-h/\ph(q)\right|^2
 \ll Nh(\log N)^7 .
\end{equation}
We use the theorem \code{LFunction_ne_zero_of_half_lt_re}
of \cite{GRH}, as in \cite[Remark 3.10]{F}. For every character $\chi\bmod q$,
$L(s,\chi)\ne0$ if $\Re s>1/2$, apart from the principal pole.
Only dyadic moduli are needed. Young's estimate for a twisted sum
over primes \cite[Lemma 10.1]{Y} uses a zero-free region near one.
It does not give the half-plane used here.

Put $Z=\log N$, $\delta=1/Z$, $\sigma=1/2+\delta$,
$A(s)=-L'(s,\chi)/L(s,\chi)$ and let $b$ indicate the principal
character. On the line $\Re s=\sigma$, $|\Im s|\le N$, and on
the horizontal segments to real part 2 at heights $\pm N$, we have
$|A(s)|\ll Z^3$. Here is a disk proof. The function
$F(s)=L(s,\chi)((s-1)/(s+1))^b$ is holomorphic and nonzero on
$\Re s>1/2$. Partial summation of
$\sum_{n\le y}\chi(n)=b\ph(q)y/q+O(q)$ gives
$|F(s)|\ll q(3+|\Im s|)$ on the disks of radius $3/2-\delta/4$
about $2+it$, $|t|\le N$. At the centre $|F|$ is bounded below
by the absolutely convergent Euler product. Subtract the central
value of a holomorphic logarithm from that logarithm, obtaining
$f$ with $\Re f<K\ll Z$. Schwarz's lemma applied to
$f/(2K-f)$ bounds $|f|$ by $O(Z/\delta)$ on the disk of radius
$3/2-\delta/2$. Cauchy's estimate on circles of radius $\delta/4$
gives $|F'/F|\ll Z/\delta^2$. Restoring the pole factor on the
indicated segments costs $O(1)$. In Lean the disk argument
handles zeta. The principal character requires removing the
Euler factor at two when $q>1$. For nonprincipal characters
Lean uses a local partial fraction estimate.

Write $\psi_\chi(y)=\sum_{n\le y}\chi(n)\Lambda(n)$.
For integral $y$ between $\lfloor N/4\rfloor$ and $5N$, finite
Perron inversion and the shift to $\sigma$ give, with $s=\sigma+it$,
\[
 \psi_\chi(y)-by=\frac1{2\pi}\int_{-N}^N A(s)y^s\,\frac{dt}{s}
                  +O(Z^3).
\]
Indeed on $c=1+1/\log y$ the truncated step kernel at $w\ne1$
has error $O(w^c\min(1,1/(N|\log w|)))$, by integration by
parts in the tails when $N|\log w|>1$. Otherwise pairing
opposite heights bounds the kernel by a constant times
$w^c(1+N|\log w|)$, using $|\sin t|\le |t|$. For $w=y/n$
outside $[1/2,2]$ the total is $O(y^c Z^2/N)$ by summing
$(\log n)n^{-c}$. Inside, the harmonic sum in $|y-n|$ costs
$O(Z^2)$, including the $O(Z)$ endpoint adjustment. The horizontal
integrals are $O(Z^3)$, and only the principal pole contributes.

Set $U=N/h$, $a(t)=A(s)/(2\pi(s+U))$ and
$W(x)=\int_{-N}^N a(t)x^s\,dt$. Then $\int |a|^2\ll Z^6/U$.
For $0\le v\le h$, summing over the starts in \eqref{slide},
\[
 \sum_n |W(n+v)|^2\ll N^2\int_{-N}^N |a(t)|^2\,dt .
\]
To see this, remove the factor $(n+v)^\sigma\ll\sqrt N$
and use duality. Majorize the indicator of $[-N,N]$ by
$\exp(1-t^2/N^2)$. The Gaussian integral for the pair $m,n$
is $O(N\exp(-c_1(m-n)^2))$ for an absolute $c_1>0$, since the
logarithms are separated by at least $|m-n|/(5N)$.
The row sums are $O(N)$, which proves the bound by
$2|u_m u_n|\le |u_m|^2+|u_n|^2$.

The difference of the two Perron integrals is exactly
\[
 W(n+h)-W(n)+U\int_0^h W(n+v)\,\frac{dv}{n+v}.
\]
This follows by integrating $x^{s-1}$ and using
$1/s=1/(s+U)+U/(s(s+U))$. Cauchy's inequality and $Uh=N$
bound the sum of its squares by $O(NhZ^6)$. The endpoint errors
cost $O(NZ^6)$. Thus uniformly in $q,\chi,h$ in the ranges above,
\begin{equation}\label{chars}
 \sum_{n=\lfloor N/4\rfloor}^{4N}
 |\psi_\chi(n+h)-\psi_\chi(n)-bh|^2\ll Nh(\log N)^6 .
\end{equation}
Orthogonality and Cauchy's inequality bound the
squared error in one reduced class by the average of the squared
character errors. The total weight of proper prime powers up to
$5N$ is $O(\sqrt N Z)$, by counting their bases and exponents.
Each occurs in at most $h$ intervals, each interval carrying at most
$O(hZ)$ weight. Their contribution to the squared norm is therefore
$O(NhZ^2)$ since $100h^2\le N$. For the passage to primes the
formal proof weakens \eqref{chars} to exponent seven before
combining the two errors. This gives \eqref{slide}.

\section{Counting the exceptions}\label{count}

We now prove Theorem~\ref{main}. Fix $\eta>0$, put
$T=\log X$, $J=\log T$ and $w=J^{-1+\eta}$.
Choose the packets through $4X$ as above and put $q=M$.
Use all primes $r\equiv1\bmod q$ in
$(\exp(\sqrt T),\sqrt X]$, denoting this set by $P$. Then
\[
 \mu=\sum_{r\in P}\frac1r\ge\frac{J}{48q},\qquad \mu w\ge64
\]
eventually. Indeed $q=J^{o(1)}$. The progression estimate used in
\cite[Sections 10.2 and 11]{Y} applies on the whole range since
$q\le\sqrt T$. Partial summation of
$\theta(y;q,1)=y/\ph(q)+O(y/\log^2 y)$ against $1/(y\log y)$
gives $(J/2-\log 2)/\ph(q)+O(1/T)$, which suffices. The Lean
proof only uses the lower bound.

\subsection*{One cofactor interval}
For a fixed $r$ put
\[
 N=\lceil X/r\rceil,\quad Z=\log N,\quad
 h=\lceil Z^{200}\rceil,\qquad Y=hZ^4.
\]
Thus $q\le Z$, $100h^2\le N$, $10h\le Y\le hZ^5$ and
$Y^{10}\le N$ uniformly for large $X$. If $X\le rn\le2X$
then $N\le n\le2N$. For such odd $rn$ the test \eqref{test}
again suffices. In fact $3h$ exceeds the threshold and $256M$,
and $5h+3\le n$, $n+5h\le4X$. Since $5h\le N$,
$hZ^4$ dominates both $500h$ and $5h\log^3(5h)$.
Finally $h\le Z^{201}$ gives $e\le Z^{206}$ and
\[
 (1+5C) B^2(De)^{14} B/2\le Z^{1+2+207\cdot14+1}
       = Z^{2902}\le T^{4000}\le r .
\]

For $N\le n\le2N$ write $z=h\lfloor n/h\rfloor$ and
$I=[z-4h,z-3h)$. Let $\mathcal E$ be the primes in $(Y,2Y]$
and $\rho=\sum_{e\in\mathcal E}1/e$. Define
\[
 f(n)=\frac{\ph(q)}h\sum_{\substack{p\in I\\q\mid 2n-1-p}}\log p,
 \quad
 F(n)=\frac{\ph(q)}{h\rho}
 \sum_{\substack{p\in I\\q\mid 2n-1-p}}\log p
           \sum_{e\in\mathcal E}\ind_{e\mid 2n-1-p},
\]
where $p$ runs over primes. Since $e$ is odd and $q$ dyadic,
$F(n)>0$ gives \eqref{test}. We show that $O(N/Z)$ cofactors fail.

First take $f(n)<1/2$. The tested class $2n-1\bmod q$ is reduced.
Put $L_0=\lceil Z^{11}\rceil$. The right-closed window starts just
after $z-4h-1$. Moving this integer start forward by less than $L_0$
changes its prime weight by at most
$L_0\log(4N)\le h/(4\ph(q))$. All these starts occur in
\eqref{slide}. Each resulting start determines its original block
since $L_0\le h$, with at most $h$ choices of $n$. Summing
\eqref{slide} over the classes, the number of such $n$ is at most
\[
 \frac{16\ph(q)^2}{h^2 L_0}\,h q K_0 NhZ^7
 \le 16K_0 N/Z ,
\]
where $K_0$ is the constant in \eqref{slide}.

\subsection*{Removing the extra divisor}
For the other failures $F=0$ and $f\ge1/2$. We use the following
variant of Young's Lemma 9.1 \cite{Y}. Young credits the fourth
moment method to \cite[Section 2]{F16}. We need the bound
\[
 \sum_{N\le n\le2N}|F(n)-f(n)|^2\le N/Z .
\]
Here is a proof with the padding and indexing used in Lean.
On $\Z/(8h)$ use representatives $0\le i,j<8h$. In block $z=ht$
put $\lambda_t(i)=\log p$ if $i<h$ and $p=ht-4h+i$ is prime,
and zero otherwise. Define
\[
 K_t(j)=\ind_{q\mid ht+j}\sum_{e\in\mathcal E}
               (\ind_{e\mid ht+j}-1/e).
\]
For $n=ht+u$, $0\le u<h$, the convolution $\lambda_t*K_t$
at $4h+2u-1$ is $h\rho(F(n)-f(n))/\ph(q)$. Indeed
$4h+2u-1-i$ is always in the chosen range for $i<h$.
The output positions in one block are distinct.

Use the unnormalized Fourier transform and
$B_0=\lfloor 2N/h\rfloor+1$ blocks starting at zero. For a fixed
frequency each $e$ contributes at most two in absolute value to
$\widehat K_t$, since $e>8h$. In the fourth power expansion
there are $O(Y^2)$ tuples without a singleton. For a singleton $e$
let $d$ be $q$ times the product of the other three primes with
repetition. Shifting $t$ by $d$ preserves their contributions and
the class modulo $q$. Over $e$ such shifts the remaining factor
sums to zero since $(hd,e)=1$. Thus every full period of $ed$
blocks cancels, also for conjugated factors. The remainder costs
$O(qY^4)$ per tuple. Consequently at every frequency
\[
 \sum_{t<B_0}|\widehat K_t|^4
      \ll B_0Y^2+qY^8\ll B_0Y^2,
\]
using $B_0\ge N/h\ge Y^9$ and $q\le Y$.
Parseval bounds the squared norm of the convolution in a block
by $O(hZ^2)\max|\widehat K_t|^2$. By Cauchy's inequality the
sum of the squared maxima is $O(B_0Y\sqrt h)$, on summing
the fourth powers over the $8h$ frequencies. The prime number
theorem on $(Y,2Y]$ gives $\rho\gg1/Z$. After normalization the
total is
\[
 \ll (Z^2/h)^2 hZ^2 B_0Y\sqrt h
 \ll NZ^6Y/h^{3/2}\le NZ^{11}/\sqrt h=o(N/Z).
\]
This proves the required estimate. Each remaining failure costs
at least $1/4$ in this sum.

\subsection*{Returning to the multipliers}
Let $E$ consist of the odd integers of $[X,2X]$ with no successful
choice of divisor and test. For each $r\in P$, division by $r$
injects its multiples in $E$ into the failed cofactors. Since
$N\le 2X/r$ and $Z\ge T/2$, there are $O(X/(rT))$ such
multiples, hence at most $Xw/(4r)$ eventually.
For $t(m)=\sum_{r\in P}\ind_{r\mid m}$ we have
\[
 \sum_{m\le2X}(t(m)-\mu)^2\le 2X\mu+2\mu |P|\le4X\mu.
\]
Indeed the first moment is at least $2X\mu-|P|$. In the second
moment bound the diagonal by $2X\mu$ and each ordered distinct
pair by $2X/(rs)$. Sum the inequality
$\mu^2\le(t(m)-\mu)^2+2\mu t(m)$ on $E$ to obtain
\[
 |E|\le 4X/\mu+Xw/2\le Xw .
\]

Finally a success at an odd multiplier persists under doubling.
Use the odd interval bound at $\min(\eta/2,1/2)$. Odd parts at
most $\sqrt X$ account for $O(\sqrt X\log X)$ multipliers.
For each power $2^a$ cover the remaining odd parts up to $X/2^a$
by intervals $[2^j,2^{j+1}]$ meeting this range. Their lower
endpoints sum to at most $2X/2^a$ and their double logarithms
are comparable to $J$. Summing over $a$ and absorbing the fixed
constant gives the asserted bound. Lean implements these two sums
by successive halving inequalities for prefix counts.
Taking $\eta=1/2$ gives the qualitative assertion. Now
$D(x)\ge\lfloor x/8\rfloor-E_8(\lfloor x/8\rfloor)$ and
$E_{64}(X)\le E_8(X)$ by three doublings. This completes the
proof of Theorem~\ref{main}.

\section{Shared formal proofs}

The project for \cite[Sections 2 and 3]{F} supplies the definition
of $H$, the calculus of widths, the Paley blocks, the packet growth
argument, the prime estimates at long endpoints and the divisor
variance. In particular the six product proof of the packet bound
provides even as well as odd lengths. We use neither the Gowers
uniformity input of \cite[Section 3.1]{F} nor its almost all
conclusion. Conversely Theorem~\ref{main} gives that conclusion for
64 without proving the other assertions of \cite{F}.

The project on orders $4P$ for primes $P\equiv1\pmod8$
\cite[Theorem 1]{FP} supplies the Lean proof of \eqref{slide},
the block and class indexing and the cofactor test. Proposition 2 of
\cite{FP} bounds an integral over real starts. Here we use the sum over integer
starts in \eqref{slide}. We count all odd multipliers in the interval,
so a saving of $1/\log N$ suffices after summation over divisors.
We do not use the conclusion of \cite[Theorem 1]{FP}.

\appendix
\section{Lean verification}\label{lean}

The standalone project is \code{submitted-lean/young-eight} at \leanrepo.
In \code{Eight/Statements.lean}, \code{missing8 X} is the set of
$m$ from 1 through $X$ for which \code{Young.H (8*m)} fails.
The theorem \code{Young.almostAllEightRate} proves the following
proposition in namespace \code{Young}.
\begin{verbatim}
def AlmostAllEightRate : Prop :=
  forall eta : Real, 0 < eta -> Filter.Eventually (fun X : Nat =>
    ((missing8 X).card : Real) <=
      X * Real.log (Real.log X) ^ (-1 + eta)) atTop
\end{verbatim}
Use Lean 4.38.0-rc2 and Mathlib at \code{3b556f8}.
In the project directory run
\begin{verbatim}
./prepare.sh
lake build
lake env lean -j1 -DElab.async=false EightAudit.lean
\end{verbatim}
The script fetches the Mathlib cache and applies the included
compatibility patches to the pinned dependencies. The last command
prints the statements, relevant definitions and axiom lists.
For each of the 19 results, \texttt{\#print axioms} reports exactly
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.

Within \code{Young} we write \code{E} for \code{Eight} and
\code{P} for \code{PrimeOrders}. A file given by its base name
is in \code{Eight/} and has suffix \code{.lean}.
The separate test in \code{E.sectionEight} (\code{Results}) uses
the intervals of \cite[Section 8]{Y} with the domain conventions
described above. The count \code{E.primeTests} (\code{PrimeTests})
allows other scales. In particular it does not assert the
prime-divisor moment of \cite[Section 11]{Y}.
The explicit row result is \code{E.finishRowsBound}
(\code{FinishRows}). Width addition uses \code{R.fit} in
\code{Young/Widths.lean}. Lean checks all results asserted here,
including Theorem~\ref{main}, \eqref{slide} and \eqref{chars}.
None of these three statements requires an unproved hypothesis.

The following table covers all numbered theorems and lemmas of
\cite{Y}. The first two rows give Theorem~\ref{main}
of this note. The last two rows refer to estimates in this note.

\smallskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.04}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\noindent\begin{tabular}{@{}P{.115\linewidth}P{.408\linewidth}P{.435\linewidth}@{}}
\toprule
Result & Declaration and file & Scope of the verification\\
\midrule
Thm.\ 1.1 & \code{almostAllEightRate}, \code{densityEight} in \code{Results}
 & Same rate and lower density, with eventual inequalities.\\
Corollaries & \code{almostAllEight}, \code{almostAll64_from_eight} in \code{Results}
 & Qualitative conclusions for 8 and 64, counting odd and even multipliers.\\
Thm.\ 2.1 & \code{E.otherWidth} in \code{Finite}
 & Same width, uniform threshold and explicit coefficient in the construction.\\
Lem.\ 3.1 & \code{E.Packets.skew}, \code{E.Packets.weighted} in \code{TwoSkew}
 & Both parts. Part (ii) allows the weaker lower bound described above.\\
Lem.\ 4.1 & \code{E.squareFactors} in \code{SquareFactors}
 & Same assertion, using a stronger order estimate.\\
Lem.\ 5.1 & \code{E.Rows.Exchange.rectangles} in \code{Rectangles},
 \code{E.Rows.Exchange.doubles} in \code{Differences}
 & Both parts in additive cost form. The two constants are 3 and 34.\\
Lem.\ 9.1 & \code{P.Removal.replacement_pow}, \code{P.uniformReplacement} in \code{Young91}
 & Variant on $[N,2N]$. Saving $Z^{-j}$ if $h\ge Z^{2j+23}$ under
 the stage bounds. We use $j=1$.\\
Lem.\ 9.2 & No corresponding theorem
 & The second moment on multiples is bypassed by \eqref{slide}.\\
Lem.\ 10.1 & No corresponding theorem
 & No sharp twisted sum over the divisor primes is used.\\
Lem.\ 10.2 & No corresponding theorem
 & The proof counts failed cofactors without comparing two scales.\\
\midrule
\eqref{slide} & \code{P.package_si} in \code{PrimeOrders/Closed.lean}
 & Sliding prime count in one reduced class, with exponent seven.\\
\eqref{chars} & \code{P.characterSix} in \code{CharacterBound}
 & Character sum before removing prime powers, with exponent six.\\
\bottomrule
\end{tabular}
\endgroup
\smallskip

\section*{Provenance}
Young proved the theorem and supplied the construction and original
count \cite{Y}. Under the author's direction, OpenAI Codex agents
running \code{gpt-6.3-astra} developed the changes of argument,
wrote the Lean proofs for this project and drafted this note.
The agents working on \cite{FP} supplied the interval estimate.
The earlier Lean development is credited in
\cite[Lean proofs and use of AI]{F}. Claude Code coordinated the
work, running \code{claude-opus-5-5} for most of it and
\code{claude-fable-5-2} for part.
A separate Codex agent running \code{gpt-6.3-astra} compared the
formal statements of Theorem~\ref{main} and the prime test,
including their definitions, with \cite[Theorem 1.1 and Section 8]{Y}.
Claude Code reran the development audit in a fresh build before the
separate check of \eqref{chars} was added. Of the 65 declarations,
two used only \code{propext} and 63 used all three axioms listed
above. A Codex agent built the standalone project from source with
the Mathlib cache and ran the audit including \eqref{chars}.
A second separate Codex agent compared every statement printed by
that audit, and each row of the table in Section~\ref{lean}, with
this note and with \cite{Y}. Claude Code checked that the standalone
sources match the snapshot and reran its audit. All 19 lists contain
exactly the three axioms above.

\end{document}